\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
pdfauthor={Huimin Zheng},
pdftitle={Integral divisibility and an eight-point lattice in K2 for Boyd's family},
pdfsubject={Integral tame kernels of elliptic curves},
pdfkeywords={Boyd, elliptic curves, algebraic K-theory, tame symbols, isogenies, elliptic Bloch group, Mahler measure}]{hyperref}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\R}{\mathbf R}
\newcommand{\QQ}{\overline{\mathbf Q}}
\newcommand{\sym}[2]{\{#1,#2\}}
\newcommand{\tf}{\mathrm{tf}}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\HH}{K_2^{T}}
\newcommand{\II}{K_2^{T,\mathrm{int}}}
\newcommand{\D}{\mathcal D}
\newcommand{\LL}{\mathcal L}
\newcommand{\B}{\mathcal B}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{\bfseries Integral divisibility and an eight-point lattice\\ in \(K_2\) for Boyd's family}
\author{Huimin Zheng}
\date{1 January 2027\\[3pt]\small\textsc{Research preprint}}
\begin{document}
\maketitle
\begin{abstract}
For every integer $a\geq 6$ we determine the exact power of two dividing a coordinate symbol from Boyd's family after pullback by a two-isogeny, in the integral tame kernel modulo torsion. The largest power is $8$ at $a=8$ and $4$ at $a=12$. At every other parameter it is $2$ if $a-4$ or $a+4$ is a power of two, and $1$ otherwise. We also determine when the two signed symbols of Dummigan, Golyshev, de Jeu and Kerr are themselves integral. The proof uses pairs of local evaluations to constrain a single global torsion correction. We then compute the lattice of integral classes whose elliptic Bloch image has an integral representative supported on a subgroup of eight points. Every class in this lattice admits a presentation by symbols of units on the complement of that subgroup, although a prescribed coefficient vector need not lift.
\end{abstract}

\section{The two integral questions}
Let \(a\ge6\) be an integer. The smooth projective curve associated with
\(x+x^{-1}+y+y^{-1}=-a\) in Boyd's family \cite{Boyd} has a coordinate
symbol \(\xi_a=\sym{x}{y}\). We study it on the two-isogenous curve
\[
 F_a:\quad V^2=D(D+a^2)(D+16).
\]
In the notation of Section~\ref{sec:maps}, let \(p_a:F_a\to C_a\)
be the isogeny with kernel generated by \((-a^2,0)\), and put
\(A=p_a^*\xi_a\). This is the curve with full rational two-torsion.
A single question about \(A\) already exhibits three kinds of behavior.
A half of \(A\) can be unramified at every closed point of the curve, yet
every choice of half modulo torsion can fail a vertical tame condition.
In other cases the correct choice of sign makes a half integral.
At two parameters one can divide further.

Write \(K_2\) additively, with Matsumoto symbols for fields.
For a smooth projective curve \(F/\Q\), write \(\HH(F)\) for the
subgroup of \(K_2(\Q(F))\) with tame symbol 1 at every closed point.
Write \(\II(F)\) for the subgroup of \(\HH(F)\) satisfying the same condition at
all vertical prime divisors of a regular proper flat model over \(\Z\).
This is the image of the model's \(K_2\) in the function field,
independent of the model \cite[Proposition~4.1 and proof]{LdJ}.
For an abelian group \(G\) write \(G_{\tf}=G/G_{\rm tors}\).
Thus \(\II(F)_{\tf}\) is viewed inside \(K_2(\Q(F))\otimes\Q\).
The kernel conditions themselves are imposed before taking this image.

The two tests used below are complementary. A ramified extension
at an odd prime makes the order of a chosen function equal to one
even when the parameter has a repeated prime factor. Comparing
points forces a choice among finitely many global torsion classes.
For higher divisions we also keep the integral cohomology class on
the projective curve before reducing it modulo two.

\begin{theorem}\label{thm:val}
Put \(u=a/4\), and use the symbols \(\alpha_{\pm u}\) of
\cite[Proposition~10.2]{DGJK} on \(F_a\), as in \eqref{eq:alpha}.
Then \(A=2\alpha_u\) in the function field and \(A\in\II(F_a)\).
The symbol \(\alpha_u\) belongs to \(\II(F_a)\) exactly when
\(a+4\) is a power of two. The corresponding criterion for
\(\alpha_{-u}\) is that \(a-4\) be a power of two.
The largest integer \(j\) for which \(A\in2^j\II(F_a)_{\tf}\) is
\begin{equation}\label{eq:result}
 j(a)=\begin{cases}
 3 & a=8,\\
 2 & a=12,\\
 1 & a\notin\{8,12\}\text{ and at least one of }a-4,a+4
       \text{ is a power of two},\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation}
\end{theorem}

For the second question put \(P=(4a,4a(a+4))\), \(T=(-a^2,0)\) and
\(S=\langle P,T\rangle\simeq\Z/4\oplus\Z/2\).
For a symbol use the point differences
\[
 \D\sym{f}{g}=\sum_{X,Y}\ord_X(f)\ord_Y(g)[Y-X].
\]
The sum is over geometric points and is taken in the rational elliptic
Bloch group specified in Section~\ref{sec:diamond}. A bracket means a
formal symbol. Define \(\LL_a\) to be the subgroup of
\(\II(F_a)_{\tf}\) for which \(\D\) has a representative
\(m[P]+n[P+T]\) with \(m,n\in\Z\). The equality of representatives
is tested in a rational group. The two final coefficients must be
integers. The original functions can have zeros and poles outside \(S\).

\begin{theorem}\label{thm:grid}
The group \(\LL_a\) is precisely the image of the integral classes
represented by integer sums of symbols with both entries rational
functions supported on \(S\). Its value is
\[
 \LL_a=
 \begin{cases}
     \Z\cdot(A/11)& a=16,\\
     \Z\cdot(A/2^{j(a)})& a\ne16 .
 \end{cases}
\]
Here support refers to the divisor of each function. Integrality is
required of the sum.
\end{theorem}

\noindent
For example at \(a=7\), the two possible point differences are forced
to occur with the same coefficient, a multiple of 16. At \(a=16\) a
relation of Lal\'in produces an odd denominator. Section~\ref{sec:lattice}
gives necessary and sufficient congruences on \((m,n)\) and explains
why lifting the class can differ from lifting that particular pair.

\subsection*{Relation with previous work}
Dummigan, Golyshev, de Jeu and Kerr \cite[Sections~10--11]{DGJK}
construct \(\alpha_u\), prove the integrality of \(2\alpha_u\) for
\(4u\in\Z\), and give indivisibility criteria. In particular, for
\(a\ge6\) their Theorem~10.8(2) gives \(j=0\) when each of
\(1-u,1+u,1-u^2\) has odd valuation at some odd prime.
This includes \(a=7,16\). Their Remark~10.3(2) should be read with
the hypotheses of that theorem. For example \(u=3\) gives an
integral \(\alpha_u\). Our criterion uses the presence of an odd
prime divisor, regardless of its multiplicity.
For example at \(a=13\) we use 3 and 17 although \(a-4=9\).
Corollary~\ref{cor:all} also treats the individual symbol for rational \(u\).

The earlier paper \cite[Theorem~1.1]{Zheng} treats \(\xi_a\) on
\(C_a\) with and without vertical conditions, and the horizontal
divisibility of \(\alpha_u\) on the isogenous curve. Here we impose
the vertical conditions on the latter curve. We give a proof
independent of the classification in \cite{Zheng}.
In particular the integral eighth at \(a=8\) can also be recovered
from the integral symbol \(\gamma^\circ\) in \cite[Section~4]{Zheng}
and the relation at level 24 in \cite[Appendix~B, Section~7]{AC}.
We return to this calculation in Section~\ref{sec:lattice}.

Rational generation by three-point classes for torsion support
is treated in \cite[Proposition~4.15]{DdJZ} and
\cite[Remarks~4.4--4.8 and Proposition~4.9]{BDLRV}.
In particular the horizontal rank bound of two for the eight points
is already available. Here we ask which integral point-difference
vectors occur after imposing all vertical conditions, even if
the initial functions have larger support.
For this we use Brunault's formulation \cite[Appendix~B]{AC}
of a theorem of Goncharov and Levin \cite{GL}.
The point-difference identities at 8 and 16 come from the work of
Lal\'in and Rogers \cite{LR} and Lal\'in \cite{Lalin}.
We give coordinates to verify them with our signs. We make no
assertion that all integral classes satisfy the support condition,
or that the lattice computation evaluates an \(L\)-value.

\paragraph{Authorship and verification.}
OpenAI Codex and its subagents developed the proofs, drafted the
manuscript and code, and conducted internal checks. No part of
the proof has been checked and understood by a human. There has
been no external peer review or formal verification. The
\href{https://github.com/huiminZheng-collab/boyd-k2-integral-lattice}{companion repository}
contains checks of selected identities and local calculations.

\section{Two pullbacks and their residues}\label{sec:maps}
For a positive rational \(k\ne4\) use
\[
 C_k:\quad v^2=d(d^2+(k^2-8)d+16),\qquad
 x=\frac{kd-v}{2(4-d)},\quad y=\frac{kd+v}{2(4-d)}.
\]
Then \(xy=-d/4\) and \(x+x^{-1}+y+y^{-1}=-k\).
Take the point at infinity as origin on each cubic. With \(c=16/a\)
we have the following maps out of \(F_a\), in the order \(d,v\):
\begin{align*}
 p_a&=\left(\frac{D(D+16)}{4(D+a^2)},
       \frac V8\left(1-\frac{a^2(a^2-16)}{(D+a^2)^2}\right)\right),\\
 p_c&=\left(\frac{4D(D+a^2)}{a^2(D+16)},
       \frac{8V}{a^3}\left(1-\frac{16(16-a^2)}{(D+16)^2}\right)\right).
\end{align*}
Substitution gives \(C_a,C_c\), respectively. Both maps send the origin
to the origin and have degree two by the horizontal coordinates.
The second formula is the first at parameter \(c\) after
\((D,V)\mapsto(16D/a^2,64V/a^3)\). Put \(C=p_c^*\xi_c\).
The notation \(C\) without a subscript denotes a symbol.

\begin{lemma}\label{lem:vertical}
For integral \(k\), \(\xi_k\) has trivial tame symbol at all divisorial
valuations. For rational nonintegral \(k\) it is horizontally unramified
and has a non-torsion tame symbol over every prime dividing its
denominator. These properties persist under finite pullback.
\end{lemma}
\begin{proof}
Use \(\partial_w\sym{f}{g}=(-1)^{ij}\overline{f^j/g^i}\) for
\(i=w(f),j=w(g)\). When \(w(k)\ge0\), a nonunit among \(x,y\)
forces their orders to have equal absolute value by the equation.
Replacing each by its inverse if necessary, both have order \(b>0\),
and their ratio reduces to \(-1\). The sign is \((-1)^{b^2+b}=1\).
Inverting an entry inverts the tame symbol.

Write \(k=A_0/B_0\) in lowest terms and take \(\ell\mid B_0\).
Putting \(y=B_0 z\) and multiplying the equation by \(B_0\)
gives \(1/z=-A_0\) at the generic point of the reduced \(x\)-line
in characteristic \(\ell\). This root is simple. Over the completion
for the Gauss valuation of \(\Q(x)\), Hensel lifting therefore gives
a branch with \(z\) a unit. Its tame symbol is
\(\bar x^{\ord_\ell(B_0)}\). Under extension of valuations the residue
is mapped into the new residue field and raised to the positive
ramification index.
\end{proof}

\subsection{An exact choice of half}
Use the functions
\begin{equation}\label{eq:functions}
 \begin{gathered}
 s=D/(4a),\quad U=4s+a,\quad W=as+4,\quad
 R=\frac{aV}{D(D+a^2)},\quad Z=\frac{4V}{D(D+16)},\\
 R^2=\frac{W}{sU},\quad RZ=1/s,\qquad
 p=\frac{1-R}{1+R},\quad q=-\frac{1-Z}{1+Z}.
 \end{gathered}
\end{equation}
The pair \(s,R\) gives the function field. Write \(x_a,y_a\) and
\(x_c,y_c\) for the pullbacks of the two coordinate pairs.
The map formulas give
\[
 x_a=-p^2y_a,\quad p y_a=-sR,\qquad
 x_c=-q^2y_c,\quad q y_c=sZ .
\]
Since \(2\sym{p}{p}=2\sym{p}{R}=0\) by skew symmetry and the
Steinberg relations for \(R,-R\), and similarly for \(q,Z\), we obtain
\begin{equation}\label{eq:twice}
 A=2\sym{p}{s},\qquad C=2\sym{q}{s}.
\end{equation}
Set
\[
 H=\sym{p}{s}+\sym{-1}{1+s},\qquad
 \theta_s=\sym{-1}{s},\quad\theta_U=\sym{-1}{U}.
\]
In particular \(2H=A\).

To identify the torsion terms use \(X=D/16,\ Y=V/64,\ u=a/4\).
Then \(Y^2=X(X+1)(X+u^2)\), and the symbol in
\cite[Proposition~10.2]{DGJK} is
\begin{equation}\label{eq:alpha}
\begin{gathered}
 v_u=(X+u^2)/Y=Z,\quad
 w_u=\frac{u(X+1)-Y}{u(X+1)+Y}=-p,\quad
 h_u=\frac{u(X+1)+Y}{X+u},\\
 \alpha_u=\sym{v_u}{w_u}+\sym{-1}{h_u}.
\end{gathered}
\end{equation}
Indeed \(\sym{p}{R}=\sym{-1}{1+R}\), so
\[
 H-\alpha_u=\sym{-1}{\frac{(1+R)(1+s)}{Zh_u}}.
\]
The second entry is \((X+u)^2/(u(X+u^2))\), of square class \(U\).
Also \(w_{-u}=1/w_u,\ h_u h_{-u}=X+1\), and \(X+1=W/4\).
Thus, with no torsion suppressed,
\begin{equation}\label{eq:signs}
 \alpha_u=H+\theta_U,\qquad -\alpha_{-u}=H+\theta_s,\qquad
 A=2\alpha_u .
\end{equation}
The order of the two coordinate functions matters for the last sign.

\subsection{Local formulas}
Let \(B=(0,0)\), so
\(\divi s=2[B]-2[O]\) and \(\divi U=2[T]-2[O]\).
At a discrete valuation \(w\) trivial or nonnegative on the integers
put \(e=w(s), r=w(U), b=w(W)\) and \(z=w(R)\).
We use these conventions also for evaluation at local points
where the displayed entries are defined and nonzero.
For the rest of this subsection \(a\) is integral, including the
auxiliary case \(a=2\).
Outside residue characteristic two one has
\begin{equation}\label{eq:H}
 \partial_w H=
 \begin{cases}
   (-1)^e & e\ne0,\\
   (-1)^r & e=0,\ \bar s=-1,\\
   1 & \text{otherwise}.
 \end{cases}
 \qquad
 \partial_w\theta_s=(-1)^e,\quad\partial_w\theta_U=(-1)^r .
\end{equation}
In fact \(2z=b-e-r\). For \(e>0\), \(b=0,\ z<0\), and
\(\bar p=-1\). For \(e<0\), \(r=e,\ b\ge e,\ z>0\), and \(\bar p=1\).
In the latter case the sign comes from \(1+s\).
When \(e=0\), use \(1-R^2=4(s^2-1)/(sU)\).
A nonzero order of \(p\) requires \(\bar s=\pm1\).
At \(\bar s=-1\), \(w(p)\equiv w(1+s)-r\bmod 2\), as required.
In characteristic two all three residues are 1 since their squares
are 1 by Lemma~\ref{lem:vertical}. All three symbols are horizontally
unramified by the divisors just given and \(a\ne4\).

If \(a-4\) has no odd prime divisor, \(H+\theta_s\) is integral
by \eqref{eq:H}, since \(U\) is a unit when \(\bar s=-1\).
If \(a+4\) has no odd prime divisor, \(H+\theta_U\) is integral.
Indeed \(r\equiv e\bmod2\) when \(e\ne0\).
For \(e=0,\bar s=1\) we have \(r=0\), and for
\(\bar s\ne\pm1,\ r>0\), the unit \(W-sU=4(1-s^2)\) forces
\(b=0\), so \(r\) is even.

\subsection{A second division with two horizontal residues}
Put
\[
 K=a+4,\qquad L=1+sR^2=K(1+s)/U,\qquad
 J_0=\sym{2/(1+R)}{s}-\sym{L}{R}.
\]
The following identity will serve both as a construction and as
an obstruction:
\begin{equation}\label{eq:J0}
 \alpha_u=2J_0-\sym{K}{-s}.
\end{equation}
Indeed, expanding \(p=4(s^2-1)/(sU(1+R)^2)\) gives
\(H=2\sym{2/(1+R)}{s}-\sym{U}{s}\).
Use \(\sym{1+s}{-s}=\sym{L}{-sR^2}=0\) to get
\(\sym{U}{-s}=\sym{K}{-s}+2\sym{L}{R}\).

\begin{lemma}\label{lem:J}
The only nontrivial horizontal residues of \(J_0\) are \(K\) at \(B\)
and \(K^{-1}\) at \(O\). If \(K=h^2\), set
\(J=J_0-\sym{h}{-s}\). Then \(2J=\alpha_u\), and at valuations
where \(2,h\) are units,
\begin{equation}\label{eq:J}
 \partial_w J=
 \begin{cases}
   \overline{(h/2)^r}&e>0,\\
   \overline{(2/h)^{b-e}}&e<0,\\
   1&e=0 .
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
At \(B\), \(e=2,\ z=-1\), and the first term of \(J_0\) gives
\(4/(sR^2)\) in the residue field, equal to \(a\). The second
contributes \(L(B)=K/a\). At \(O\), \(e=-2,\ z=1\), so the product
is \(1/(4L(O))=1/K\).

For \(e=0\) and \(K,2\) units the computation for \(J_0\) and \(J\)
is the same. If \(z<0\), use \(\overline{L/(sR^2)}=1\)
to cancel the factors. If \(z>0\) use \(\bar L=1\).
For \(z=0\) the result is \(\bar s^{w(1+R)}\bar R^{w(L)}\).
Here \(w(L)>0\) forces \(\bar s=-1,\bar R=\pm1\), and
\(w(1+R)>0\) forces \(\bar s=\pm1\).
If both reductions are \(-1\), then
\(w(1+R)=w(1+s)-r=w(L)\). This also finishes the horizontal
calculation without any square hypothesis.

For \(e>0\), \(2z=-e-r<0\) and \(w(L)=-r\).
The tame sign in the product is \((-1)^{z(r-e)}=1\).
The remaining unit reduces to \((2/h)^e(sR^2/L)^z\), with
\(sR^2/L\) reducing to \(4/h^2\). For \(e<0\),
\(r=e,\ 2z=b-2e>0\), and \(\bar L=\overline{h^2/4}\).
The resulting exponent of \(2/h\) is \(e+2z=b-e\).
\end{proof}

\section{One torsion correction for all local tests}\label{sec:edge}
We explain the part of the integral edge construction of
\cite{DGJK,Zheng} needed here. Work on \(F=F_a\) with integer \(a\ge6\) or
\(a=2\). Two facts are essential. A single choice of a torsion
correction must work at all places, and a test for a further division
may need the cohomology of the projective curve.

\subsection{The edge on the projective curve}
Let \(Y_0=F\setminus\Sigma\) be a common affine open on which all
entries of the symbols in use are units. Include \(O\) in \(\Sigma\).
The geometric localization sequence and the principal polarization give
\begin{equation}\label{eq:open}
 0\longrightarrow M=T_2F(1)\longrightarrow
 M_0=H^1_{\et}(\overline{Y_0},\Z_2(2))
 \xrightarrow{\partial}
 L_\Sigma=\Z_2[\bar\Sigma]^0(1)\longrightarrow0 ,
\end{equation}
where the superscript \(0\) indicates degree zero. The same sequence
holds at every finite level \(N=2^n\).

To a sum of symbols associate the sum of cups of its two Kummer classes
in \(H^2_{\et}(Y_0,\mu_N^{\otimes 2})\). Since the geometric affine
curve has zero \(H^2\), Hochschild--Serre gives an edge to
\(H^1(\Q,M_0/N)\). Its kernel is precisely the image from the base
field. Indeed the term of bidegree \((1,1)\) has no incoming
differential, and the remaining filtration term comes from \((2,0)\).
No surjectivity of the edge is needed. The compatible edges give a
continuous class in \(H^1(\Q,M_0)\). For inverse limits of these
finite coefficient modules each fixed class has finitely many
cocycle representatives, differing by coboundaries. Compactness
supplies compatible representatives and likewise compatible preimages
for coboundaries. This argument concerns degree one only.

Cups respect Steinberg relations after shrinking the open. In the
finite \'etale cover \(z^N=f\), the norm of \(1-z\) is \(1-f\)
and the pulled-back Kummer class of \(f\) vanishes. The projection
formula gives the assertion and the norm of \(z\) gives
\(\sym{f}{-f}=0\) for cups. With the constant slot first, the
component of the edge under \(\partial\) at a deleted closed point
is the Kummer class of the tame symbol over its residue field.
Indeed in the Laurent series field at that point the principal
units are \(N\)-th powers. The inertia edge pairs a constant with
a uniformizer to give the Kummer class of the constant, and pairing
the uniformizer with itself gives the sign from \(-1\).

In particular, horizontal closure gives a unique lift to
\(H^1(\Q,M)\). For existence, the inclusion of \(L_\Sigma\) into
the twisted permutation module splits using \(O\), so Shapiro's
lemma detects its degree-one classes at the individual points.
For uniqueness, \(H^0(\Q,L_\Sigma)=0\), since even over a splitting
field \(\Z_2(1)\) has no invariants. This last argument is integral
and need not work modulo two. The lifts agree after shrinking, and
each relation in the function field uses only finitely many
Matsumoto relations. This gives a homomorphism
\[
 \HH(F)\longrightarrow H^1(\Q,M),\qquad \eta\longmapsto z_\eta .
\]

\begin{lemma}\label{lem:twist}
The torsion in \(H^1(\Q,M)\) is generated by \(z_{\theta_s}\)
and \(z_{\theta_U}\).
\end{lemma}
\begin{proof}
It is the connecting image of
\(H^0(\Q,F[2^\infty](1))\) by the rationalization sequence of \(M\).
An invariant of exact order four, untwisted, has rational horizontal
coordinate and is negated by complex conjugation. The halves of \(B\)
have \(D=\pm4a\) and are all real. The halves of \(T\) and of
\(B+T=(-16,0)\) have respective coordinates
\[
 -a^2\pm a\sqrt{a^2-16},\qquad -16\pm4\sqrt{16-a^2},
\]
by duplication. None is rational in the stated range, as is seen
by factoring \(a^2-b^2=16\) and checking \(a=2\) separately.
Thus the twisted invariants are exactly \(F[2](1)\).

For \(f=s,U\), its geometric Kummer class
\(c_f\in H^1_{\et}(\overline{Y_0},\Z_2(1))\)
is Galois invariant. Modulo two it comes from \(\divi(f)/2\) on
the projective curve, hence from \(B,T\), respectively.
If \(b_0\) is a basis of \(\Z_2(1)\), the connecting cocycle for
\(c_f\otimes b_0/2\) modulo \(M_0\) is the Kummer cocycle for
\(-1\) times \(c_f\). This is the open edge of \(\sym{-1}{f}\).
By naturality and uniqueness of the lift, these are the two
required connecting images in \(H^1(\Q,M)\).
\end{proof}

\begin{prop}\label{prop:tests}
Suppose \(\eta,\gamma\in\HH(F)\) have the same image modulo torsion.
There exist fixed \(\epsilon,\delta\in\{0,1\}\) such that
\(\eta'=\eta+\epsilon\theta_s+\delta\theta_U\) has
\(z_{\eta'}=z_\gamma\). For this same pair the following hold
on a sufficiently small common Zariski open.
\begin{enumerate}
\item If \(\gamma\in\II(F)\), the two-primary part of the tame
symbol of \(\eta'\) evaluated at local points is constant over
each finite extension of each odd-adic field.
\item If \(\gamma=2\zeta\) with \(\zeta\in\HH(F)\), the quadratic
Hilbert symbol of \(\eta'\) is constant on local points over each
of \(\R,\Q_2\), and \(z_{\eta'}\) is zero modulo two.
\end{enumerate}
\end{prop}
\begin{proof}
Lemma~\ref{lem:twist} gives the fixed pair. At each finite level
the difference of the two cups comes from the base field, hence
has constant value. In the first case take an actual lift of
\(\gamma\) to \(K_2\) of a regular proper model
\cite[Proposition~4.1 and proof]{LdJ}. The lift and the symbol
expression agree in \(K_2\) on a smaller open by passage to the
generic point. A local point there extends to the valuation ring
by properness. Its evaluation of \(\gamma\) therefore has trivial
tame symbol by localization. For residue field of size \(q_0\)
take \(N=2^{v_2(q_0-1)}\). The local field contains \(\mu_N\).
The tame formula for the Hilbert symbol \cite{CF} raises the tame
residue to \((q_0-1)/N\), up to inversion, detecting precisely its
two-primary part. In the second case use the level-two cup and
linearity of the integral edge. Our local point calculations
persist on nonempty local open sets and thus avoid any finite
set of extra deletions.
\end{proof}

\begin{lemma}\label{lem:comp}
In \(H^1(\Q,M/2)=H^1(\Q,F[2](1))\) one has
\[
 z_{\alpha_u}\bmod2=\chi_{a+4}\,B
\]
where \(\chi_d\) is the quadratic character of \(d\) with values
in \(\F_2\). This is nonzero if \(a+4\) is not a square.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:J}, the open edge of \(J_0\) admits a cocycle
\(d_g\) with boundary exactly
\(\kappa_K(g)([B]-[O])\), with \(\kappa_K\) an integral Kummer
cocycle of \(K\). Indeed the classes agree in \(H^1(\Q,L_\Sigma)\)
and a correcting coboundary lifts by \eqref{eq:open}.
The geometric class \(c_{-s}\) has boundary \(2([B]-[O])\).
Hence
\[
  2d_g-\kappa_K(g)\otimes c_{-s}
\]
takes values in \(M\) and represents the unique lift in
\eqref{eq:J0}. When reducing this cocycle we can compute inside
\(M_0/2\) because \(M/2\to M_0/2\) is injective on coefficients.
The reduction of \(c_{-s}\) comes from \(B\). This computes the
projective cocycle before passing to cohomology. Finally all
two-torsion is rational, so no nonzero cocycle here is a coboundary.
\end{proof}

\section{Point differences and the two exceptional relations}\label{sec:diamond}
For an elliptic curve \(F/\Q\), take
\[
 \B_{\QQ}(F)=\Z[F(\QQ)]/
 \big\langle [U_1]+[-U_1],\ \D\sym{f}{1-f}
   \ :\ U_1\in F(\QQ),\ f\in\QQ(F)^\times,\ f\ne1 \big\rangle .
\]
Here \(\D\) in the relations means the convolution of the two divisors
given in the introduction. We work in
\(\B(F)=\B_{\QQ}(F)^{\Gal(\QQ/\Q)}\otimes\Q\).
The map
\begin{equation}\label{eq:GL}
  \D:\HH(F)\otimes\Q\longrightarrow\B(F)
\end{equation}
is injective by Goncharov--Levin \cite[Theorem~3.8]{GL} in the form
of Brunault \cite[Appendix~B, Definition~7.3 and Theorem~7.5]{AC}.
Our difference is \(Y-X\), hence \(\D=-\beta\) for Brunault's map.
Localization identifies \(K_2(F)\otimes\Q\) with the rational
horizontal kernel since \(K_2\) of a number field is torsion.
Relations can be computed over \(\QQ\) because the inclusion of
invariants stays injective on tensoring with \(\Q\).
We use \eqref{eq:GL} only for horizontally closed rational classes.

On \(C_k\), write \(R_k=(4,4k)\). Its double is \((0,0)\).
The orders of \(x,y\), listed from \(O\) around the cyclic subgroup
generated by \(R_k\), are respectively
\[
 f=(-1,1,1,-1),\qquad g=(-1,-1,1,1).
\]
This follows by substitution at \(d=0,4,\infty\), using \(xy=-d/4\).
On \(F_a\), duplication gives \(2P=B\), and \(T\) is independent of
\(P\). The maps satisfy
\[
 p_a(P)=R_a,\quad p_a(T)=O,\qquad p_c(P)=R_c,\quad p_c(T)=2R_c .
\]
Thus the full preimage of each cyclic subgroup is \(S\).
In the row \(iP+jT\), \(0\le i<4\), with \(j=0\), both pairs of
pullbacks have orders \(f,g\). For \(j=1\) the orders are unchanged
for \(A\) and negated for \(C\). The one-row sums
\(\sum f_i g_{i+1}\) and \(\sum f_i g_{i-1}\) are \(4,-4\).
Taking both rows and using inversion gives
\begin{equation}\label{eq:DC}
 \D(A)=16[P]+16[P+T],\qquad
 \D(C)=16[P]-16[P+T].
\end{equation}

\begin{lemma}\label{lem:lines}
In \(\HH(F_a)\otimes\Q\), \(A=4C\) at \(a=8\), and \(A=11C\)
at \(a=16\).
\end{lemma}
\begin{proof}
We give explicit versions of the relations in
\cite[Sections~3.5--3.6]{LR} and \cite[Sections~4--5]{Lalin}
to fix the signs and the field of the auxiliary points.
In any of the coordinates below let parallel lines with equations
\(\ell_{\mathcal L},\ell_{\mathcal M}\) have distinct intercepts
and vertical coordinate coefficient 1. Use the Steinberg pair
\[
 \left(\frac{\ell_{\mathcal M}-\ell_{\mathcal L}}{\ell_{\mathcal M}},
       \frac{\ell_{\mathcal L}}{\ell_{\mathcal M}}\right).
\]
Its divisors are \(f=3[O]-\mathcal M,\ g=\mathcal L-\mathcal M\),
where each script letter denotes the intersection triple with
multiplicity. For a non-self-inverse index \(h\) on the finite group
containing these triples, the coefficient after inversion is
\begin{equation}\label{eq:line}
 \lambda_h=\sum_i (f_i g_{i+h}-g_i f_{i+h}).
\end{equation}

At \(a=8\) index \(iP+jT\) by \(i+4j\) with the first index
taken modulo 4. The lines \(V=4D+256\) and \(V=4D\) have triples
\((1,4,7)\) and \((2,5,5)\), respectively. This gives
\((\lambda_1,\lambda_5)=(6,-10)\).

At \(a=16\) use \(X=D/16,\ Y=V/64\), put \(q_5=\sqrt5\),
and take \(G=(14-6q_5,90-42q_5)\). Then \(2G=P=(4,20)\)
in these coordinates, \(4G=B\), and \(5G\) is the conjugate of \(G\).
Index \(iG+jT\) by \(i+8j\) with the first index taken modulo 8.
Write \(m_\pm=2\pm q_5\). The lines \(Y=mX+b_1,\ Y=mX+b_2\)
give the table below. The last column lists \(\lambda_h\) for
\(h=2,10,1,3,9,11\) in that order.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
 \(m\)&\((b_1,b_2)\)&\(\mathcal L\)&\(\mathcal M\)& coefficients\\
\midrule
 \(m_-\)&\((16m,20-4m)\)&\((1,8,15)\)&\((2,11,11)\)&\((-3,3,4,2,-3,-5)\)\\
 \(m_+\)&\((16m,20-4m)\)&\((5,8,11)\)&\((2,15,15)\)&\((-3,3,-2,-4,5,3)\)\\
 \(3\)&\((8,0)\)&\((2,9,13)\)&\((4,10,10)\)&\((4,-6,2,-2,2,-2)\)\\
\bottomrule
\end{tabular}
\end{center}
The triples can be checked by factoring
\(X(X+1)(X+16)-(mX+b_i)^2\), followed by \eqref{eq:line}.
Subtracting the first two rows from the last gives
\((10,-12,0,0,0,0)\).
In the two cases the relations \(6[P]-10[P+T]=0\) and
\(10[P]-12[P+T]=0\), respectively, now imply the assertions by
\eqref{eq:DC} and \eqref{eq:GL}.
\end{proof}

\section{Exact integral divisibility}\label{sec:div}

\subsection{Odd primes and the choice of sign}
At an odd prime \(\ell\), take the unramified quadratic extension
of \(\Q_\ell\) and then adjoin \(\pi=\sqrt{\ell}\). Normalize the
valuation by \(w(\pi)=1\). Compare two points over this one field.
At the reference point choose the reduction of \(s\) to be a nonzero
square distinct from \(1,-1\), possible since \(\ell^2\ge9\).
For the three rows below the reductions of \(R^2\) there are
\(1/\bar s,-1/\bar s,1/\bar s^2\), respectively. Each is a nonzero
square, so the reference point lifts and all three tame symbols are 1.
Here are the second points and the conditions imposed by
Proposition~\ref{prop:tests}(1) on a putative integral representative
of the class of \(H\).
\begin{equation}\label{eq:odd}
\begin{array}{@{}cccccc@{}}
\toprule
 \text{prime} &s&\partial H&\partial\theta_s&\partial\theta_U
   &\text{condition over }\F_2\\
\midrule
 \ell\mid a-4&-1+\pi&-1&1&-1&\delta=1\\
 \ell\mid a+4& 1+\pi& 1&1&-1&\delta=0\\
 \ell\mid a  & \pi&-1&-1&-1&\epsilon+\delta=1\\
\bottomrule
\end{array}
\end{equation}
In the first two rows \(r=b=1,\ e=0\), and
\(\overline{R^2}=-1\). In the third \(e=r=1,\ b=0\), and
\(\overline{s^2R^2}=1\). These simple roots lift, and \eqref{eq:H}
gives the entries. The ramification ensures that a positive
valuation of \(a-4\) or \(a+4\), of whatever multiplicity over
\(\Q_\ell\), is at least two in the test field.

For the actual symbol \(H+\theta_U\), the second row gives a
nontrivial evaluation whenever an odd prime divides \(a+4\).
Similarly the first row excludes \(H+\theta_s\) if an odd prime
divides \(a-4\). A symbol coming from the model has trivial evaluated
tame symbol on a common open, as in Proposition~\ref{prop:tests}.
Together with \eqref{eq:signs} and the integral constructions in
Section~\ref{sec:maps} this proves both assertions about the signed
symbols. For an arbitrary half modulo torsion the first two rows
are incompatible if both kinds of prime exist. This proves the
criterion for \(j(a)\ge1\).

\begin{cor}\label{cor:all}
For \(u\in\Q\setminus\{0,1,-1\}\) the symbol \(\alpha_u\) of
\eqref{eq:alpha} is integral if and only if \(4u\in\Z\) and
\(|4u+4|\in\{1,2,4,8,\ldots\}\).
\end{cor}
\begin{proof}
Take \(a=|4u|\). Equation~\eqref{eq:signs} gives
\(2\alpha_{-|u|}=-2\alpha_{|u|}\) on the same curve.
If \(a\) is nonintegral, both doubles have non-torsion residue
by Lemma~\ref{lem:vertical}. For positive integral \(a\ne4\),
the proof of \eqref{eq:H} and the two signed constructions in
Section~\ref{sec:maps} apply unchanged. The second and first
rows of \eqref{eq:odd} exclude odd divisors of \(a+4\) and
\(a-4\) for integrality of \(\alpha_{|u|}\) and
\(\alpha_{-|u|}\), respectively. This only uses evaluation of
actual integral classes and needs no description of the torsion edge.
\end{proof}

\subsection{Excluding quarters away from the two exceptions}
If \(A\) has an integral quarter modulo torsion, there is a
\(\gamma=2\zeta,\ \zeta\in\II(F_a)\), with the same class as \(H\).
Both tests of Proposition~\ref{prop:tests} must then hold for the
same \((\epsilon,\delta)\).

First suppose \(a-4=2^m,\ a\ne8,12\). Both \(a+4\) and \(a\) have
odd prime factors, by factoring \(2^m+8\) and \(2^m+4\).
The forced class for the tests is \(H+\theta_s\).
At \(s>0\) its real Hilbert sign is positive. For \(-1<s<-4/a\)
we have \(U>0,\ W<0,\ 0<R^2<1\), whence \(p>0,\ 1+s>0\).
Here the sign of \(H\) is positive and that of \(\theta_s\)
is negative. This contradicts constancy.

Next suppose \(a+4=2^m\) with \(m\) odd, necessarily \(m\ge5\).
Now \(a-4\) and \(a\) have odd prime factors. The forced correction
gives \(H+\theta_U=\alpha_u\). Lemma~\ref{lem:comp} gives a nonzero
reduction in the projective curve's cohomology, a contradiction.

It remains to consider \(a+4=h^2\) with \(h=2^n,\ n\ge3\), before
treating \(8,12\). Any quarter has the class of \(J\) of
Lemma~\ref{lem:J}. Choose odd primes \(\ell_-\mid h-2\) and
\(\ell_+\mid h+2\), which exist and are distinct. Both divide \(a\).
Use the third row of \eqref{eq:odd}. At the reference point
\(\partial J=1\), whereas at \(s=\pi\) it is \(h/2\) modulo the
prime by \eqref{eq:J}. These signs are \(1,-1\), respectively.
The corrections \(\theta_s,\theta_U\) both have sign \(-1\) at
both test points \(s=\pi\). Applied to \(J\), the first test of
Proposition~\ref{prop:tests} forces \(\epsilon+\delta\) to be both
zero and one. Thus no integral representative of this quarter exists.

\subsection{Two dyadic certificates}
For odd units \(v,w\in\Z_2^\times\) the quadratic Hilbert symbol
\([2^iv,2^jw]_2\) is \((-1)\) to the power
\[
 \frac{v-1}{2}\frac{w-1}{2}
    +i\frac{w^2-1}{8}+j\frac{v^2-1}{8}
 \pmod 2
\]
by the usual explicit formula \cite[Chapter~III]{Serre}.
For \(a=12\) choose \(h=-4\). In \eqref{eq:J} at an odd prime a
nontrivial value requires that prime to divide \(a\). Indeed for
\(e>0\) and \(a\) a unit we have \(r=0\), and for \(e<0\) we have
\(b=e\). At 3, \(h/2\equiv1\). In residue characteristic two use
\(2J=\alpha_u\) and integrality of \(\alpha_u\).
Thus \(J\) is an integral quarter.

Set \(t=2/(h(1+R))\). Since
\(J=\sym{t}{s}-\sym{L}{R}-\sym{h}{-1}\)
and \([h,-1]_2=-1\), the evaluations are
\begin{center}\small
\begin{tabular}{@{}ccccccccc@{}}
\toprule
 \(s\)&\(R^2\)&\(R\bmod8\)&\(v_2(L)\)&\([t,s]_2\)&\([L,R]_2\)&
 \(J\)&\(\theta_s\)&\(\theta_U\)\\
\midrule
 \(7\)&\(11/35\)&5&4& \(+\)&\(+\)&\(-\)&\(-\)&\(+\)\\
 \(15\)&\(23/135\)&1&5& \(-\)&\(+\)&\(+\)&\(-\)&\(+\)\\
\bottomrule
\end{tabular}
\end{center}
Both squares are \(1\bmod8\). Choose the root \(1\bmod4\) and
square modulo 16 to determine its class modulo 8. The order of
\(t\) is \(-2\), and its odd parts are \(1,3\bmod4\), respectively.
No correction makes the two signs of \(J\) equal. Hence the class of
\(J\) is not even a horizontal double modulo torsion.

At \(a=8\) use \(F_8\simeq F_2\) via \((D,V)\mapsto(D/4,V/8)\).
The class \(C\) is the pullback of \(A\) for parameter 2.
On \(F_2\) the symbol \(\eta=H+\theta_s\) is integral
since \(|2-4|=2\), and \(2\eta\) pulls back to \(C\).
Lemma~\ref{lem:lines} gives \(A=8\eta\) modulo torsion after
transport. At parameter 2, \eqref{eq:J0} gives
\(\eta=2J_0-\sym{6}{-s}+\theta_s+\theta_U\).
The corresponding table is
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
 \(s\)&\(R^2\)&\([6,-s]_2\)&\(\theta_s\)&\(\theta_U\)\\
\midrule
 \(3\)&\(5/21\)&\(-\)&\(-\)&\(-\)\\
 \(7\)&\(3/35\)&\(+\)&\(-\)&\(-\)\\
\bottomrule
\end{tabular}
\end{center}
Again both squares are \(1\bmod8\) and neither correction can
remove the variation. This rules out a further division and
completes the proof of Theorem~\ref{thm:val}. In particular \(A\)
has infinite order in every case.

\section{The lattice and its presentations}\label{sec:lattice}
\begin{prop}\label{prop:pair}
For \(m,n\in\Z\) there is a class \(z\in\II(F_a)_{\tf}\) with
\(\D(z)=m[P]+n[P+T]\) exactly in the following cases.
The class in the last column is unique.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 Parameter & Condition & Class\\
\midrule
 \(a\ne 8,16\) & \(m=n\in 2^{4-j(a)}\Z\) & \(mA/16\)\\
 \(a=8\) & \(16\mid5m+3n\) & \(\dfrac{5m+3n}{16}\cdot\dfrac A8\)\\[4pt]
 \(a=16\) & \(16\mid6m+5n\) & \(\dfrac{6m+5n}{16}\cdot C\)\\[3pt]
\bottomrule
\end{tabular}
\end{center}
\end{prop}
\begin{proof}
For any rational horizontal class \(z\), \eqref{eq:DC} and
injectivity in \eqref{eq:GL} give
\begin{equation}\label{eq:recovery}
 \D(z)=m[P]+n[P+T]\quad\Longleftrightarrow\quad
 z=\frac{m+n}{32}A+\frac{m-n}{32}C.
\end{equation}
The right side maps to the left side by direct substitution.
This requires no independence of the two brackets.

For \(a\ne8,16\), \(c=16/a\) is nonintegral.
Lemma~\ref{lem:vertical} gives a non-torsion residue of \(C\) at
a vertical valuation, where \(A\) and every integral class have
trivial residue. For the latter assertion pull back a model lift
to the valuation ring by properness. Taking residues tensored
with \(\Q\) in \eqref{eq:recovery} forces \(m=n\). Now use
Theorem~\ref{thm:val}. Indeed for odd \(r\), membership of
\(rA/2^b\) in the integral image implies membership of \(A/2^b\)
by B\'ezout applied to \(r,2^b\). No finite generation is required.

At \(a=8\) the right side of \eqref{eq:recovery} is
\((5m+3n)A/128\) by Lemma~\ref{lem:lines}. At \(a=16\) it is
\((6m+5n)C/16\), and \(C\) is integral by \(c=1\).
Here \(A=11C\) and \(j(16)=0\), so \(C\) cannot be halved in the
integral image. The same B\'ezout argument proves both rows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grid}]
All three generators in the table occur. Take the pairs
\((2^{4-j(a)},2^{4-j(a)})\), \((2,2)\), and \((1,2)\),
respectively. An integral sum of symbols of \(S\)-units on \(F_a\)
has point differences in \(S\) with integer coefficients. Inversion
leaves only \([P]\) and \([P+T]\) in the rational group.

Conversely, the generators just found admit such presentations.
The two coordinate pairs are supported on \(S\) by Section~\ref{sec:diamond}.
The divisors of \(s,U,W\) are twice the differences from the origin
of \(B,T,B+T\), respectively. The zeros of \(s-1,s+1\) lie at
\(\pm P,\pm(P+T)\). The formulas for \(R^2,1-R^2,L\) show that
\(R,1\pm R,p,L\) are also units off \(S\). Thus the halves
\eqref{eq:signs} and the quarter \(J\) for \(a=12\) use only this
support. At \(a=8\) the isomorphism to \(F_2\) preserves \(s\)
and interchanges the roles of \(U,W\) up to constants. It carries
the eight-point sets onto one another and pulls \(R\) at parameter
2 back to \(Z\). The integral eighth constructed above therefore
has the required support. At \(a=16\) use \(C\) itself.
\end{proof}

\subsection*{Why the specified vector need not lift}
Before imposing Steinberg relations, combine the point differences
of an integer sum of \(S\)-unit symbols by inversion alone, discarding
self-inverse terms. Write \((m_0,n_0)\) for the two remaining
coefficients. Then
\[
 4\mid m_0+n_0,\qquad 4\mid m_0-n_0 .
\]
Indeed push the two divisors in a symbol to each of the two cyclic
quotients of order four used in \eqref{eq:DC}.
For either pushed divisor \(d\), principality gives
\(\sum d_i=0,\ \sum i d_i\equiv0\bmod4\).
Both coordinates of \((d_0-d_2,d_1-d_3)\) are therefore even.
The determinant of the two such vectors is the antisymmetric
correlation at shift one in that quotient. These two correlations
are \(m_0+n_0\) and \(m_0-n_0\), respectively, after summing.
At \(a=16\), \(C\) admits the final representative \((1,2)\)
by Proposition~\ref{prop:pair}. Indeed
\((16,-16)-(1,2)=3(5,-6)\), which vanishes by the parallel-line
relation over \(\Q\). Yet \((1,2)\) violates both congruences.
Thus equality of the two groups of classes cannot be strengthened
to an assertion about every prescribed vector prior to the relations.

\begin{remark}
To compare with the earlier eighth at \(a=8\), put
\(X'=D/4,\ Y'=V/8\) in the model of \cite[Section~4]{Zheng}.
In those coordinates \(A_0=P,\ Q=B+T\). The two divisors of
\(\gamma^\circ\) there are \(2[P]-2[-P]\) and
\(2[B+T]+2[O]-2[P]-2[-P]\).
Their convolution is \(8([P+T]-[P])=-\D(C)/2\).
Thus \(\gamma^\circ=-C/2=-A/8\) rationally, using
Lemma~\ref{lem:lines}. This also agrees with Brunault's calculation
on \(X_0(24)\) in \cite[Appendix~B, (7.5)--(7.6) and Theorem~7.6]{AC}.
Indeed in his coordinates \((D/16+2,V/64)\) the points
\(p_1=(0,2)\), \(p_2=(1,0)\) give \(P=p_1+p_2,\ P+T=-p_1\),
and our point-difference convention is \(-\beta\).
The proof above gives a separate representative via parameter 2.
\end{remark}

\end{document}